\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}

\section{Near-Linear Preprocessing for Reachability After Two Vertex
Failures in DAGs and Reducible
Flowgraphs}\label{near-linear-preprocessing-for-reachability-after-two-vertex-failures-in-dags-and-reducible-flowgraphs}

Idris Ali Shaik\\
Independent researcher (unaffiliated)\\
shaikidris@apache.org

\textbf{Version 1.4.1, 29 November 2026.}

\subsection{Abstract}\label{abstract}

We construct a single-source reachability oracle for directed acyclic
graphs and reducible flowgraphs. After preprocessing, a query specifies
a target and up to two failed vertices and asks whether a path to the
target survives. For \(n\) vertices and \(m\) arcs, the deterministic
construction takes \(O((n+m)\log(n+2))\) time and \(O(n+m)\) working
words. The oracle retains \(O(n)\) words and answers in \(O(1)\)
worst-case time. The construction groups vertices by their immediate
dominator. Within each group, the pairs whose deletion disconnects
another vertex form a forest. An identity for exits from dominator
subtrees reduces a query to a constant number of tree-path extrema. The
same preprocessing bound gives a subgraph with at most four incoming
arcs per vertex preserving all two-failure answers. When the target is
fixed before preprocessing, we obtain the same space and query bounds
for three arbitrary vertex failures. A Lean 4 formalization of Theorem
1.1, including its resource bounds, is registered with
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000076&version=1}{Palomar}.

\subsection{1. The oracle}\label{the-oracle}

A single vertex \(a\) disconnects a reachable target \(t\) from a source
\(r\) exactly when every \(r\)-to-\(t\) path visits \(a\). The dominator
tree stores that relation for every target. Two vertices can disconnect
\(t\) even if neither lies on every path. For this problem Choudhary
gives a linear-space, constant-query-time oracle for general directed
graphs with \(O(mn)\) preprocessing {[}Cho16, Cho17{]}. We ask whether
one can retain these query and space bounds while building the oracle in
near-linear time when the graph is acyclic.
\hyperref[statement-1-1]{Theorem 1.1} does so and also applies to
reducible flowgraphs.

The graph is given by adjacency lists with \(n\ge1\) vertices, \(m\) arc
occurrences and a specified source \(r\). Parallel arcs are allowed.
Write \(L=\lceil\log_2(n+2)\rceil\). For a set \(F\) of failed vertices
let \(R(F)\) be the vertices reachable from \(r\) in \(G-F\). A path may
have length zero, and \(R(F)=\varnothing\) if \(r\in F\). Each query
starts from the original graph. A vertex dominates another if it lies on
every path from the source to that vertex. A flowgraph is
\emph{reducible} exactly when removing the arcs whose heads dominate
their tails leaves a DAG {[}HU74{]}. The cyclic case below assumes
reducibility on the vertices reachable from \(r\). Costs count
deterministic operations on words of \(\Theta(\log(n+m+2))\) bits, or
\(\Theta(\log(S+2))\) bits for an explicit batch of size \(S\).

\hypertarget{statement-1-1}{}

\textbf{Theorem 1.1 (two-failure reachability oracle).} For a DAG or a
reducible flowgraph with fixed source \(r\), one can construct an index
in \(O((n+m)L)\) time and \(O(n+m)\) working words. The index occupies
\(O(n)\) words. Given any original target \(t\) and any set \(F\) of at
most two original vertices after construction, it decides whether
\(t\in R(F)\) in \(O(1)\) worst-case time.

The index retains the original tail of each arc leaving a dominator
subtree. A failure inside the subtree may disable some exits and leave
others reachable. All the tails disabled by that failure lie in one
interval of dominator-tree preorder. It therefore suffices to know the
smallest and largest ranks of the tails whose exits lead to the target.
Sections 2 and 3 identify the separating pairs.
\hyperref[statement-4-1]{Theorem 4.1} expresses the exits at one pair in
terms of the exits at its child. Section 5 uses this identity to recover
the two extrema in constant time.

\hypertarget{statement-1-2}{}

\textbf{Corollary 1.2 (listed target sets).} Suppose \(q\) queries
specify failure sets \(F_i\) of size at most two and explicit target
lists \(T_i\). Put \(M=\sum_i|T_i|\) and \(S=n+m+q+M\). Computing one
Boolean \([T_i\cap R(F_i)\ne\varnothing]\) per list takes
\(O((n+m)L+q+M)\) total time and \(O(S)\) working words, including
construction. A single list given later takes \(O(1+|T_i|)\) time.

\emph{Proof.} Build the oracle once. Scan each list until a target
survives or the list is exhausted. This makes at most \(M\)
constant-time probes. Reading the failure sets and writing the \(q\)
answers costs \(O(q)\), including empty lists. \ensuremath{\square}

\hypertarget{statement-1-3}{}

\textbf{Corollary 1.3 (three failures with a fixed target).} Fix \(t\)
as well as \(r\) before construction on a DAG or a reducible flowgraph.
An index built in \(O((n+m)L)\) time and \(O(n+m)\) working words
retains \(O(n)\) words and decides whether \(t\in R(F)\) in \(O(1)\)
worst-case time for any later set \(F\) of at most three vertices. Two
targets fixed in advance can both be answered within the same bounds.

The proof in Section 6 orders three internal failures along the DAG. A
path survives if it can bypass the last failure from a tail reachable
after the first two. With a fixed target, we can prepare the candidate
tails for every position of the last failure.
\hyperref[statement-6-2]{Corollary 6.2} selects a subgraph that
preserves all two-failure answers using at most \(4(n-1)\) original
arcs.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Single-source oracle
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Failures and target
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Build time
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Retained words
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Query time
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Choudhary, general digraphs {[}Cho17, Theorem 3.2{]} & Up to two
vertices, any later target & \(O(mn)\) & \(O(n)\) & \(O(1)\) \\
\hyperref[statement-1-1]{Theorem 1.1}, DAGs and reducible flowgraphs &
Up to two vertices, any later target & \(O((n+m)L)\) & \(O(n)\) &
\(O(1)\) \\
\hyperref[statement-1-3]{Corollary 1.3}, same graph classes & Up to
three vertices, fixed target & \(O((n+m)L)\) & \(O(n)\) & \(O(1)\) \\
\hyperref[statement-5-3]{Proposition 5.3}, Lean-verified implementation
on DAGs & Up to two vertices, any later target & \(O((n+m)L^2)\) &
\(O(n)\) & \(O(L)\) \\
\end{longtable}
}

\textbf{Related work.} Choudhary tests for detours around failed
vertices on two independent spanning trees {[}Cho16, Theorem 13{]}. Our
preprocessing uses topological order, first to find the separating pairs
and then to compute the exits between them. Teslenko and Dubrova
construct a linear-size representation of all double dominators of a
given vertex in linear time {[}TD15{]}. In our path orientation this
fixes the target. Teslenko describes the quadratic cost of building
separate chain representations for all vertices {[}Tes08, §3.9{]}.
Teslenko, Dubrova and Tenhunen combine the prepared dominator chains of
\(k\) supplied circuit vertices in \(O(k\log n)\) time {[}TDT06,
§§5--6{]}. Theorem 1.1 constructs one index from the input graph and
accepts the target at query time.

The graph on siblings in the dominator tree is Tarjan's derived graph
{[}GT15, §3{]}. For binary decision diagrams, Karplus represents
two-cuts by child pairs linked to the next cut and gives a
quadratic-time construction {[}Kar88, §§2.3--2.4{]}. Here the sibling
graph retains original arc tails, the cut forest permits arbitrary
indegrees, and exit information passes between adjacent cuts.
Proposition 5.3 states the bounds of the DAG implementation verified in
Lean 4 {[}ShaL26{]}.

\subsection{2. Where a surviving path can leave a
block}\label{where-a-surviving-path-can-leave-a-block}

Discard vertices unreachable from \(r\), retaining a translation for
original identifiers. They can never become reachable through deletions.
Also discard them from failure sets. On the retained graph, \(a\)
\emph{dominates} \(v\) if every \(r\)-to-\(v\) path contains \(a\). The
dominators of \(v\) are its ancestors in a tree \(\mathcal D\) rooted at
\(r\). Write \(D(a)\) for the subtree rooted at \(a\), including \(a\).
Thus deleting \(a\) loses exactly \(D(a)\). We can find \(\mathcal D\)
within \(O((n+m)L)\) time and linear working space by the simple
Lengauer--Tarjan algorithm {[}LT79{]}.

\textbf{Removing cycles in a reducible flowgraph.} After finding
\(\mathcal D\) on the reachable graph, remove every arc \(x\to w\) for
which \(w\) dominates \(x\), including self-loops. A simple surviving
path could use such an arc only by visiting \(w\) twice, since its
prefix to \(x\) already contains \(w\). Every reachable target admits a
simple path. Deleting all these arcs together therefore preserves
\(R(F)\) for \emph{every} vertex-failure set \(F\). The Hecht--Ullman
characterization {[}HU74{]} says the remaining graph is acyclic exactly
when the reachable flowgraph is reducible. Dominator preorder intervals
test every arc in one scan. Ordinary dominators are preserved as well,
since the reachable sets after single deletions agree. In the sequel
\(G\) denotes this reachable DAG.

For a vertex \(d\) of \(\mathcal D\) with children, call each child
subtree \(D(u)\) a \emph{block} of \(d\). Define \(H_d\) to have root
\(d\) and one vertex for each child. An original arc \(x\to y\) is
assigned to \(d=\operatorname{idom}(y)\), the parent of \(y\) in
\(\mathcal D\). If \(x=d\), insert \(d\to y\). Otherwise insert
\(u\to y\), where \(u\) is the child above \(x\). In both cases label
the inserted arc with its original tail \(x\). Two arcs with the same
quotient endpoints may have different labels.

\hypertarget{statement-2-1}{}

\textbf{Lemma 2.1 (sibling quotients).} Each \(H_d\) is a rooted DAG in
which deleting any nonroot vertex loses only that vertex. Paths through
the blocks project to paths in \(H_d\), and a quotient path lifts
through any chosen sequence of its labelled arcs. Across all \(d\) there
are at most \(2n\) vertex copies and one quotient arc per retained
original arc.

\emph{Proof.} Any arc into a strict descendant of \(u\) from outside
\(D(u)\) would allow a source path to that descendant avoiding \(u\).
Thus entry from outside a block is at its root. Every vertex of the
block has an internal path from its root. Indeed, a source path to it
passes through the root and could only reenter at that root, which
acyclicity prevents. The same reasoning applies to \(D(d)\).

Every strict dominator of \(y\) dominates the tail \(x\) of an entering
arc, since any source path to \(x\) extends to \(y\). The tail lies
outside \(D(y)\), since otherwise \(y\) would precede \(x\),
contradicting the arc \(x\to y\). The quotient arc is therefore well
defined, and its tail precedes its head in original topological order.
Project an original path segment starting at \(d\) and ending at a child
of \(d\) by replacing each visit to a block by its root. Conversely,
upon entering a block, follow an internal path to the original tail of
the next specified arc. This lifts the quotient path, including the
choice among parallel exits.

For distinct children \(u,y\), the vertex \(u\) does not dominate \(y\).
A path to \(y\) avoiding \(u\) avoids its whole block. The suffix from
\(d\) projects to a path avoiding \(u\) in \(H_d\). Hence every nonroot
vertex there has immediate dominator \(d\). Each child occurs once as a
child and at most once as a quotient root. Arc assignment uses the
unique parent of its head. \ensuremath{\square}

If the source fails, or if an original target was discarded, the answer
is immediate. A single retained failure is handled by a dominator
ancestry test. For two comparable failures the higher one suffices,
since every source path visiting the lower one also visits the higher
one. Suppose henceforth \(a,b\) are incomparable in \(\mathcal D\). Let
\(d\) be their lowest common ancestor and \(u,v\) the distinct children
of \(d\) above them. Write \(B=\{u,v\}\). For a pair \(B\) in \(H_d\),
let \(Z(B)\) be all vertices lost on deleting \(B\), including \(B\),
and let \(J(B)=Z(B)\smallsetminus B\) be its \emph{proper losses}.

For \(y\in J(B)\) and \(s\in B\), let \(X^B_s(y)\) be the set of
original tails on quotient arcs \(s\to w\) such that \(w\) reaches \(y\)
in \(H_d-B\). A direct arc to \(y\) qualifies. Both endpoint sets are
nonempty. Deleting the other endpoint alone preserves \(y\), and the
surviving path must visit \(s\). Its last exit from \(s\) supplies a
tail. Number the vertices of the original dominator tree in preorder.
The ranks in \(D(a)\) form the half-open interval
\(I(a)=[\operatorname{tin}(a),\operatorname{tout}(a))\), where
\(\operatorname{tout}(a)\) is the first rank after the subtree. For a
nonempty set \(X\) of original vertices write \[
 \sigma(X)=\bigl[\min_{x\in X}\operatorname{tin}(x),\,\max_{x\in X}\operatorname{tin}(x)\bigr],
 \qquad \sigma^B_s(y)=\sigma(X^B_s(y)).
\] Set \(\sigma(\varnothing)=\varnothing\).

\hypertarget{statement-2-2}{}

\textbf{Lemma 2.2 (last-exit test).} Every target outside \(D(d)\), and
\(d\) itself, survives. A target in \(D(u)\) survives precisely when
\(a\) does not dominate it, with the symmetric rule for \(D(v)\). For a
target in a third block \(D(y)\), it survives if \(y\notin J(B)\). If
\(y\in J(B)\), it survives precisely when \[
 \sigma^B_u(y)\nsubseteq I(a)\quad\text{or}\quad \sigma^B_v(y)\nsubseteq I(b).
\]

\emph{Proof.} Outside \(D(d)\) there is a path avoiding \(d\), so it
avoids both failures. The two failures follow \(d\) in topological
order. To reach a target in \(D(u)\) that \(a\) does not dominate, first
reach \(u\) avoiding \(b\). This prefix avoids \(a\), a strict
descendant of \(u\) in this case. Take the internal suffix of a path to
the target avoiding \(a\). It avoids \(b\) because it stays in \(D(u)\).
If \(a=u\), every target of this block is lost. The same argument
applies in \(D(v)\).

A third block has no internal failure, so reaching \(y\) suffices. A
quotient path avoiding \(B\) lifts by Lemma 2.1. Otherwise, consider a
surviving physical path and its last exit from either of the two failure
blocks. Its tail is reachable, and the remaining quotient path avoids
\(B\). Conversely, any such reachable tail extends to \(y\) along the
labelled arc and its continuation through failure-free blocks. The
preceding within-block test determines which tails are reachable. For
nonempty \(X\), all its tails lie in \(D(a)\) precisely when its
smallest rank is at least \(\operatorname{tin}(a)\) and its largest rank
is strictly below \(\operatorname{tout}(a)\). Applying these two
comparisons at each endpoint gives the displayed test. \ensuremath{\square}

\subsection{3. A forest of separating
pairs}\label{a-forest-of-separating-pairs}

Fix one sibling quotient \(H\) with root \(\rho\). Its dominator tree is
flat, which means every nonroot vertex is a child of \(\rho\). We use
\(B\) only for pairs of distinct nonroot vertices. Many pairs have no
proper loss. Those with a proper loss can all be found in one
topological sweep.

\hypertarget{statement-3-1}{}

\textbf{Lemma 3.1 (forest of proper losses).} There is a rooted forest
with one node for each pair \(B\) with \(J(B)\ne\varnothing\), and a
label \(c(y)\) for each vertex of \(H\). Adjoin an artificial root \(0\)
above all forest roots, allowing \(c(y)=0\). For every real pair \(B\),
\(y\in J(B)\) precisely when \(B\) is an ancestor of \(c(y)\), with
ancestry inclusive. A real child \(P\) of a real parent \(B\) satisfies
\(P\subseteq Z(B)\) and \(J(P)\subseteq J(B)\). Every vertex in
\(P\smallsetminus B\) follows both endpoints of \(B\) in topological order.
There are at most \(|V(H)|\) real forest nodes.

\emph{Proof.} A proper loss of a pair follows both endpoints. Before its
later endpoint, that deletion has no effect and the earlier endpoint
alone loses only itself. Consider the first proper loss. Every
predecessor is already lost, so each belongs to the pair. There must be
two distinct predecessors, since a unique nonroot predecessor would by
itself disconnect the vertex. Thus the two predecessors are precisely
the failed pair. Each pair with a proper loss has such a first vertex,
and the vertex determines the pair.

Now process \(H\) in topological order. At \(\rho\) and at vertices with
an arc directly from \(\rho\), use label \(0\). Assume the statement
about ancestor labels holds for earlier vertices. Every earlier real
forest edge from \(B\) to \(P\) was installed with \(P\subseteq Z(B)\).
This implies \(Z(P)\subseteq Z(B)\) even for future vertices. Indeed, a
path surviving \(B\) cannot visit an unreachable vertex, so avoids
\(P\).

At another vertex \(y\), let \(m_y\) be the latest distinct predecessor.
A pair that properly loses \(y\) must lose all its predecessors. If that
pair omits \(m_y\), it properly loses \(m_y\) and occurs on the ancestor
path of \(c(m_y)\). On that path the real pairs losing every predecessor
form a prefix starting nearest the artificial root, by the nesting of
the \(Z\) sets. Let \(B_*\) be the deepest such pair, or \(0\) for an
empty prefix. Conversely every real pair in this prefix properly loses
\(y\), since its endpoints already precede \(m_y\).

If a pair contains \(m_y\), each other predecessor can be lost only by
being its other endpoint. It precedes \(m_y\) and a singleton deletion
disconnects only itself. Since \(y\) has no direct source arc, it has at
least two distinct predecessors. The only additional pair is therefore
\(P=\{p,m_y\}\) when these are exactly its predecessors. Install \(P\)
immediately below \(B_*\), and set \(c(y)=P\). If this key already
occurs, reuse the node. Its parent is determined by the labels and raw
memberships at \(p,m_y\), fixed when those vertices were processed. If
there is no additional pair, use \(c(y)=B_*\). Whenever \(B_*\) is real,
both endpoints of the new pair belong to \(Z(B_*)\), as required for the
induction. A pair first encountered at this step cannot acquire an
earlier proper loss by the first-vertex argument.

The proper-loss sets are now inverse images under \(c\) of forest
subtrees. This gives \(J(P)\subseteq J(B)\). A fresh endpoint in
\(P\smallsetminus B\) lies in \(Z(B)\smallsetminus B\), so the initial topological
observation places it after both old endpoints. \ensuremath{\square}

\hypertarget{statement-3-2}{}

\textbf{Lemma 3.2 (constructing the forest).} On a flat quotient with
\(n_H\) vertices and \(m_H\) labelled arcs, the labels \(c(y)\) and the
pair forest can be built in \(O((n_H+m_H)L)\) time and \(O(n_H+m_H)\)
working words. The labels, parents, depths, one ancestor pointer per
node and endpoint pairs occupy \(O(n_H)\) words.

\emph{Proof.} In each incoming row gather the distinct predecessors with
a timestamp array and record the latest one, \(m_y\). Keep the labelled
arcs for Section 5. For a row with exactly two distinct nonroot
predecessors and no root arc, form the key consisting of their ordered
ranks. Sort the at most \(n_H\) candidate keys in \(O(n_H L)\) time and
link equal keys to a common array cell. The first row processed with a
given key fills the cell with its new pair node. Later rows reuse it.

We need ancestor queries while the forest is growing. Use Myers's
skew-binary stack {[}Mye83, §§3--4{]}. Each node has a depth, a parent
and a jump pointer \(j\), with \(j(0)=0\). To insert a child \(v\) of
\(p\), put \(a=j(p)\) and \(b=j(a)\). If the jumps from \(p\) to \(a\)
and from \(a\) to \(b\) have equal positive lengths, set \(j(v)=b\).
Otherwise set \(j(v)=p\).

The list of ancestors starting at \(v\), up to but excluding 0, consists
of blocks of sizes \(2^k-1\), \(k\ge1\). Sizes increase from the front,
with equality allowed only between the first two. A jump skips the
leading block. Insertion either adds a singleton or joins the new head
and the two equal leading blocks. This proves the invariant and shows
that jump length depends only on depth. To find an ancestor at a given
depth, jump whenever the jump stays at or below that depth and otherwise
take a parent step. There are \(O(L)\) whole blocks before the answer.
In the block containing the answer a parent step splits the block into
two equal smaller blocks, of which at most one is skipped. Thus there
are \(O(L)\) moves. The same argument applies to finding a boundary
defined by a monotone predicate on the ancestor path, since each
proposed landing can be tested.

The lowest common ancestor (LCA) of two online nodes also takes \(O(L)\)
moves. Equalize their depths. While the nodes differ, jump both when
their jump endpoints differ and otherwise take both parents. At equal
depths the jumps have equal lengths, and their endpoints differ exactly
when the landing is strictly below the LCA. Thus the traversal searches
for a single depth boundary, with the same block bound.

For a head with no root arc and latest predecessor \(m_y\), consider the
path from \(0\) to \(C=c(m_y)\). For a quotient vertex \(z\), let
\(r_C(z)\) be the depth of the last real node on this path whose lost
set contains \(z\), or zero if none does. By Lemma 3.1 the qualifying
nodes form a prefix. Every real node through
\(U=\operatorname{LCA}(C,c(z))\) properly loses \(z\). Below \(U\), a
node covers \(z\) exactly when \(z\) is an endpoint of its pair, a
constant-time test. If \(C=U\) or \(z\in C\) for real \(C\), return
\(\operatorname{depth}(C)\). Otherwise climb from \(C\), skipping a
block whenever its landing is strictly below \(U\) and still omits
\(z\). At the first parent equal to \(U\) or containing \(z\), return
that parent's depth. This computes the cutoff in \(O(L)\) time for each
remaining predecessor.

The real ancestors of \(C\) all properly lose \(m_y\). Consequently the
depth of \(B_*\) in Lemma 3.1 is the minimum of
\(\operatorname{depth}(C)\) and all the other predecessors' cutoffs. One
ancestor lookup retrieves \(B_*\). Each distinct predecessor is
processed once at its head, so the total work is \(O((n_H+m_H)L)\). The
temporary rows and permanent node arrays give the stated space bounds. \ensuremath{\square}

\subsection{4. Transferring exits between nested
cuts}\label{transferring-exits-between-nested-cuts}

The forest tells us whether deleting two \emph{whole} blocks loses a
target. A physical failure can lie strictly inside either block, in
which case some of its exits remain usable. The following identity
computes exactly which original tails have to be tested. We use the
notation \(X^B_s(y)\) of Section 2 in a fixed quotient \(H_d\).

\hypertarget{statement-4-1}{}

\textbf{Theorem 4.1 (exit transfer).} Let \(P\) be a real child of a
real pair \(B\) in the forest of \(H_d\). For each \(s\in B\) and
\(y\in J(P)\), \[
 X^B_s(y)
   = \bigcup_{p\in P\smallsetminus B} X^B_s(p)
      \ \cup\
      \begin{cases}
        X^P_s(y), & s\in P,\\
        \varnothing, & s\notin P .
      \end{cases}
\] The union over fresh endpoints is independent of \(y\).

\emph{Proof.} Lemma 3.1 puts \(y\) and every fresh endpoint
\(p\in P\smallsetminus B\) in \(J(B)\), so all the sets on the left and in
the union are defined. For each fresh \(p\), deletion of the other
endpoint of \(P\) preserves \(y\). A surviving path must visit \(p\),
since deleting both endpoints loses \(y\). Its suffix from \(p\) to
\(y\) avoids the two earlier endpoints of \(B\). Appending the suffix to
any exit witnessing \(X^B_s(p)\) proves that this tail belongs to
\(X^B_s(y)\).

For the inherited term, write \(B=\{s,v\}\) and \(P=\{s,p\}\). Take an
arc out of \(s\) whose continuation to \(y\) avoids \(P\). If that
continuation visits \(v\), choose a source path to \(v\) avoiding \(s\),
possible by flatness. The path also avoids \(p\), which follows \(v\).
Concatenating this prefix with the continuation from \(v\) would reach
\(y\) after deleting \(P\). Thus the continuation also avoids \(v\), and
the original tail belongs to \(X^B_s(y)\).

Conversely, take an arc witnessing \(X^B_s(y)\). If its continuation
visits a fresh endpoint \(p\), the prefix of that continuation to \(p\)
places the tail in \(X^B_s(p)\). Otherwise the continuation avoids
\(P\), since it already avoids all of \(B\). For \(s\in P\) this gives
the inherited term. For \(s\notin P\), there exists a source path to
\(s\) avoiding \(P\). Every fresh endpoint follows \(s\), and the at
most one shared endpoint cannot by itself dominate \(s\). Concatenation
with the chosen arc and continuation would survive \(P\), a
contradiction. This also covers disjoint parent and child pairs. \ensuremath{\square}

\textbf{A graph that needs both terms.} Take the seven vertices
\(r,U,V,\ell,h,p,y\) and exactly the arcs in these three paths: \[
 r\longrightarrow U\longrightarrow\ell\longrightarrow p\longrightarrow y,
 \qquad r\longrightarrow V\longrightarrow p,
 \qquad U\longrightarrow h\longrightarrow y .
\] Figure 1 pairs the original DAG with its quotient \(H_r\). The arcs
from \(U\) in the quotient carry their original tail labels.

\begin{figure}
\centering
\includegraphics[width=0.94\linewidth,height=\textheight,keepaspectratio,alt={Figure 1. The original DAG and its quotient at r. The exit labelled \textbackslash ell reaches the fresh endpoint p. The exit labelled h reaches y directly and contributes through the shared endpoint U.}]{figures/exit-transfer-example.pdf}
\caption{\textbf{Figure 1.} The original DAG and its quotient at \(r\).
The exit labelled \(\ell\) reaches the fresh endpoint \(p\). The exit
labelled \(h\) reaches \(y\) directly and contributes through the shared
endpoint \(U\).}\label{fig-exit-transfer}
\end{figure}

The block \(D(U)\) contains \(\ell\) and \(h\). In \(H_r\), the pair
\(B=\{U,V\}\) properly loses \(p\) and \(y\). Its child \(P=\{U,p\}\)
properly loses \(y\). For the shared endpoint \(U\), the first term of
the identity contributes the physical tail \(\ell\) on the exit to
\(p\). The inherited term contributes \(h\) on the direct exit to \(y\).
Deleting \(h,V\) leaves the route through \(\ell\), whereas deleting
\(\ell,V\) leaves the route through \(h\). Deleting \(U,V\) removes
both. This is why storing only the separating pair, or keeping only one
of the two terms, loses information about the original target.

\subsection{5. Building and querying the
index}\label{building-and-querying-the-index}

Lemma 2.2 needs only the smallest and largest preorder ranks of the exit
tails. For two nonempty intervals define \[
  [l,h]\sqcup[l',h']=[\min(l,l'),\max(h,h')].
\] The empty interval is the identity. Then
\(\sigma(X\cup Y)=\sigma(X)\sqcup\sigma(Y)\), including when either set
is empty. This associative operation takes constant time on rank pairs.
We can therefore apply Theorem 4.1 directly to the summaries.

\hypertarget{statement-5-1}{}

\textbf{Lemma 5.1 (compressed exit summaries).} Given the completed
forest and its jump pointers in \(H_d\), the original-tree preorder
ranks, and the labelled quotient arcs, one can build a base vector of
two intervals for each vertex with a real label and two constant-size
maps for each real pair node. For any \(y\in J(B)\) these records
recover both intervals \(\sigma_s^B(y)\), \(s\in B\), in \(O(L)\) time.
Building the records takes \(O((n_H+m_H)L)\) time and \(O(n_H+m_H)\)
working words. They occupy \(O(n_H)\) words after construction.

\emph{Proof.} Order the endpoints in each pair by topological number.
For a real forest edge from child \(P\) to parent \(B\), form a map with
two output coordinates. In coordinate \(s\in B\), its constant is the
join of \(\sigma_s^B(p)\) over the fresh endpoints \(p\). If \(s\in P\),
join that constant with the input coordinate for \(s\). Otherwise return
the constant. Theorem 4.1 proves the map's effect for every target below
\(P\). In particular its constants can be shared. Composing two maps of
this form again gives two such coordinates. For a coordinate that copies
an intermediate input, join the outer constant with the corresponding
inner constant and retain the inner input slot if present. A coordinate
with no input slot keeps its outer constant. Composition requires only a
constant number of interval joins.

Process the vertices of \(H_d\) in topological order. Store at \(y\) the
two summaries for its deepest pair \(c(y)\) when that pair is real. When
a pair \(P\) first appears at such a vertex \(y\), install its map to
its parent \(B\) \emph{before} computing the base at \(y\). If \(B\) is
real, each fresh endpoint \(p\) precedes \(y\) and lies in \(J(B)\). Its
base at \(c(p)\) is already present. Every real pair on the path from
\(c(p)\) up to \(B\) properly loses \(p\), so that pair first appeared
no later than \(p\). Evaluating the maps along this path gives the
constants needed for the new edge. A map to the artificial root may
return two empty coordinates since no exit query asks for that root.

Now let \(B=c(y)\) be real. Inspect every entering arc \(z\to y\). If
\(z=s\in B\), join the singleton interval of its original tail's
preorder rank into coordinate \(s\). Otherwise \(z\in J(B)\), since an
unfailed route to \(z\) would extend to \(y\) after deletion of \(B\).
Evaluate the stored maps from \(c(z)\) to \(B\) on the base at \(z\),
and join both coordinates into the base at \(y\). Every admissible exit
is included by considering the last arc of its witnessing path. Every
contribution extends to a witnessing path. The predecessor \(z\) is
earlier than \(y\), so all these reads are available.

For each real node \(v\) store the map to its parent \(p\) and the map
to its jump ancestor. If \(j(v)=p\), the maps coincide. In the merge
case of Lemma 3.2, compose, in order of traversal, the edge map from
\(v\) to \(p\), the jump map from \(p\) to \(a=j(p)\) and the jump map
from \(a\) to \(j(a)\). The jumps start at proper ancestors of \(v\).
Those pairs were already present when the sweep of Lemma 3.1 first
encountered \(v\), so their maps are available in the same topological
order. Thus installing the jump map takes constant time once the edge
map is known. To evaluate a base at a specified ancestor, follow the
jumps and parent steps of Lemma 3.2, applying one map at each move. This
takes \(O(L)\) time.

Each entering arc requires at most one such evaluation, and each new
pair needs at most two to obtain its fresh-endpoint constants.
Initializing the bases and storing the maps takes constant time per
record. Lemma 3.1 bounds the number of pair nodes by \(n_H\), giving the
construction and space bounds. \ensuremath{\square}

\hypertarget{statement-5-2}{}

\textbf{Lemma 5.2 (constant-time lookup on the completed forest).} For
each flat quotient, \(O(n_H)\) additional words built in \(O(n_H L)\)
time suffice for the following queries in \(O(1)\) worst-case time.
Given distinct nonroot \(u,v,y\), test whether \(y\in J(\{u,v\})\) and,
if so, return its pair node and both exit intervals. Given a real
ancestor pair \(A\) of a real pair \(C\), also return the first edge
below \(A\) on which each endpoint of \(A\) disappears, if it disappears
by \(C\).

\emph{Proof.} Equip the completed forest, with dummy root 0, with static
lowest-common-ancestor and level-ancestor indexes {[}BFC00, BFC04{]}.
Each uses linear construction time and space and returns its answer in
constant time. Write \(\operatorname{LA}(v,h)\) for the ancestor of
\(v\) at depth \(h\).

\textbf{Finding the pair.} Order \(u,v\) by topological rank with
\(u<v\). If \(B=\{u,v\}\) properly loses any vertex, the first such
vertex has predecessor set \(\{u,v\}\). Its construction in Lemma 3.1
attaches \(B\) to an ancestor of \(c(v)\). The node \(B\) cannot itself
be an ancestor of \(c(v)\), since \(v\in B\) excludes \(v\in J(B)\). Let
\(U=\operatorname{LCA}(c(v),c(y))\). If \(B\) is an ancestor of
\(c(y)\), its parent must be \(U\). Thus when \(c(y)\ne U\) it suffices
to inspect the child
\(\operatorname{LA}(c(y),\operatorname{depth}(U)+1)\). It has endpoints
\(u,v\) exactly when \(y\in J(B)\). When \(c(y)=U\), there is no
qualifying child.

\textbf{Finding a dropped endpoint.} Suppose \(s\in X\) disappears at a
child \(Y\). If \(s\) reappeared at a descendant of \(Y\), nesting would
put \(s\) in \(Z(Y)\smallsetminus Y=J(Y)\subseteq J(X)\), contradicting
\(s\in X\). Thus an endpoint occurs on a contiguous portion of any
descending path. For each occurrence of \(s\) in a real pair \(X\),
store its \emph{birth depth}, the depth of the highest consecutive
ancestor carrying \(s\). This is copied from the parent occurrence when
it exists and otherwise set to the current depth.

On each edge \(X\to Y\) record the endpoints of \(X\) missing from \(Y\)
and their birth depths. Give the edge weight equal to the least recorded
depth or \(+\infty\) for an empty record. Edges out of 0 also have
weight \(+\infty\). For an ancestor \(A\) and descendant \(C\), inspect
the edge range \[
   (A,C]=\{\,X\to Y:A\prec Y\preceq C\,\},
\] where \(\preceq\) is inclusive forest ancestry. This range starts
with the edge \textbf{leaving} \(A\) and is empty for \(A=C\). A record
on the range names a dropped endpoint of \(A\) exactly when its birth
depth is at most \(\operatorname{depth}(A)\). At most two edges have a
qualifying record. Find an edge of minimum weight in the full range. If
it qualifies, report each record on that edge whose birth depth meets
the threshold. Repeat the minimum test on each of the two remaining edge
ranges, ignoring empty ranges. Three minima find all drops, including
two at the same edge. For example, if \(r\) feeds \(a,b\), both feed
\(x,y\), and \(x,y\) feed \(t\), the pairs \(\{a,b\}\) and \(\{x,y\}\)
are parent and child. Both original endpoints disappear on that single
edge.

\textbf{Reading the exit intervals.} For each real pair \(X\), create
one node for each of its two endpoint occurrences. For a child \(Y\) and
each \(s\in X\), join the occurrence at \(X\) to its occurrence at \(Y\)
if retained, or to a new leaf for the drop \((X\to Y,s)\) otherwise.
Assign this edge the constant for \(s\) in the map of Lemma 5.1. Attach
every occurrence born without a parent occurrence to a common root with
an empty-interval edge. This tree has at most two occurrence nodes and
two drop leaves per real pair, in addition to its root.

Now take \(A=\{u,v\}\), \(y\in J(A)\) and \(C=c(y)\). For an endpoint
\(s\in A\) that persists to \(C\), join the intervals on the path
between its two occurrences and its base interval at \(y\) for that slot
of \(C\). For an endpoint that drops, join the intervals from its
occurrence at \(A\) through the drop leaf found above. Theorem 4.1 gives
exactly \(\sigma_s^A(y)\) by this rule. At a retained occurrence the map
adds its edge constant and inherits the next value. At a drop its
constant is the whole value. A path with no edges contributes the empty
interval.

It remains to implement the extrema. For a tree with \(N\) nodes and
weighted edges, process the edges in decreasing weight, breaking ties by
edge ID. When an edge joins two components, make their two current roots
the children of a new node labelled by that edge. For distinct original
nodes, their LCA in this reconstruction tree identifies an edge of
minimum weight on their original path, since this is the edge that first
joins the two components. Increasing weight gives a maximum. Sorting and
disjoint-set unions take \(O(N\log(N+1))\) time and \(O(N)\) words,
including the linear-space LCA index {[}DLW14, BFC00{]}. Use this
construction once on drop weights and twice on the occurrence tree for
lower and upper interval endpoints. Empty intervals contribute neutral
extrema and can be encoded by ranks outside the valid range. In each
nonempty range the LCA identifies an edge as well as its value, so the
two ranges left by a drop are available from its endpoints. The number
of lookups per query is bounded by an absolute constant. \ensuremath{\square}

\subsubsection{Proof of Theorem 1.1}\label{proof-of-theorem-1.1}

Apply the reachable-subgraph and reducibility reduction in Section 2,
then topologically order the DAG. Equip \(\mathcal D\) with preorder
intervals, LCA and level ancestor. For an arc \(x\to y\) let
\(d=\operatorname{idom}(y)\). When \(x\ne d\), the child below \(d\)
containing \(x\) is \(\operatorname{LA}(x,\operatorname{depth}(d)+1)\).
An array gives each child its local quotient index, so one pass assigns
all labelled arcs. The quotient vertex counts sum to at most \(2n\), and
the quotient arc counts sum to at most \(m\). Lemmas 3.2, 5.1 and 5.2
together cost \(O((n+m)L)\) time and \(O(n+m)\) peak words.

Translate the query IDs. Source failure and initial target
unreachability settle the answer immediately. If all failed IDs were
discarded or the failure set was empty, the retained target survives.
Use ordinary ancestry for one failure or two comparable failures.
Otherwise find \(d\), the LCA of the two failures, and their child
blocks \(u,v\). Lemma 2.2 decides targets outside \(D(d)\), at \(d\), or
inside either failure block using only ordinary ancestry. For a target
in a third block rooted at \(y\), use Lemma 5.2. If \(y\) survives
deletion of the two block roots it is reachable. Otherwise test the two
returned intervals by Lemma 2.2, matching each coordinate to its failed
vertex. This costs constant time, including for a failed target. Store
the inverse dominator preorder in one array for Section 6, then discard
the arc lists and construction arrays. The ID translations, dominator
and pair trees, node bases and static lookup structures use \(O(n)\)
words in total. \ensuremath{\square}

\hypertarget{statement-5-3}{}

\textbf{Proposition 5.3 (the logarithmic-query DAG implementation).} On
a DAG with specified source there is a deterministic word-RAM
implementation that, from the explicit adjacency lists, builds an index
in \(O((n+m)L^2)\) operations with \(O(n+m)\) peak words, retains
\(O(n)\) words, and decides any later two-failure reachability query in
\(O(L)\) operations from the index alone.

\emph{Proof.} In Lemma 3.2 one may instead binary-search the depth of
\(B_*\) and rescan the distinct predecessors at each probe, testing
endpoint equality or ancestry of their labels with skew jumps. This
gives the stated construction bound. Store the finished forest's
preorder intervals and sorted pair keys for \(O(L)\) lookup. In the
ordinary dominator tree mark an edge to a largest child subtree at each
nonleaf. Ascending between the resulting marked paths to find an LCA
crosses \(O(L)\) unmarked edges because each such ascent at least
doubles subtree size. Sorted child intervals locate a block by binary
search. Use Lemma 5.1 to read the two exit intervals using jumps, then
apply Lemma 2.2. These operations require \(O(L)\) time per query and
the retained arrays use linear space. This is the resource contract
proved for the word-RAM implementation in {[}ShaL26{]}. \ensuremath{\square}

\subsection{6. Two pivots, a sparse subgraph and a third
failure}\label{two-pivots-a-sparse-subgraph-and-a-third-failure}

Sometimes the query asks whether \emph{any} member of a set \(X\)
survives. For two failures this disjunction can be represented by at
most two vertices, which we call pivots. They may lie upstream of \(X\).
Their second property, that deleting them preserves the largest possible
reachable side among cuts of \(X\) of size at most two, will let us
select representatives that actually belong to \(X\).

\hypertarget{statement-6-1}{}

\textbf{Lemma 6.1 (two-pivot summaries).} On the completed index of
Theorem 1.1, a set \(X\) of bounded cardinality has a summary \(C_2(X)\)
of at most two vertices computable in \(O(1)\) time. For every
\(|F|\le2\), \[
    X\cap R(F)\ne\varnothing
       \quad\Longleftrightarrow\quad C_2(X)\cap R(F)\ne\varnothing .
\] Moreover, \(X\cap R(C_2(X))=\varnothing\), and every \(F\) with
\(|F|\le2\) that disconnects all of \(X\) satisfies
\(R(F)\subseteq R(C_2(X))\). Two summaries can be merged in \(O(1)\)
time. Thus an arbitrary list \(X\) can be summarized in one pass in
\(O(1+|X|)\) time and \(O(1)\) additional words.

\emph{Proof.} Work on the DAG from Section 2. Remove initially
unreachable members of \(X\). Return the empty set for an empty input.
Otherwise let \(d\) be the LCA of \(X\) in \(\mathcal D\). If
\(d\in X\), return \(\{d\}\). Every path to \(X\) visits \(d\), and
every cut killing \(d\) leaves a reachable side contained in
\(R(\{d\})\). This includes \(d=r\).

\textbf{Choosing the quotient pair.} Suppose \(d\notin X\). Let \(Y\) be
the child roots of \(d\) whose subtrees meet \(X\). There are at least
two. A cut killing \(X\) while leaving \(d\) alive must have two
failures strictly below \(d\). Paths from \(d\) to its descendants can
stay inside \(D(d)\), and one internal failure cutting all of \(X\)
would be a deeper common dominator. They must occupy different child
blocks. If both were in one block, another member of \(Y\) could be
reached avoiding that whole block, and hence so could a target below it.
Replacing both failures with their block roots gives a quotient pair
cutting all of \(Y\).

Find a quotient cut \(P\) whose reachable side contains that of every
quotient pair cutting \(Y\). If \(|Y|=2\), take \(P=Y\). Every path
surviving a cut of \(Y\) avoids \(Y\). If \(|Y|\ge3\), the latest root
\(v\) in \(Y\) must be a proper loss of every such pair. A pair
containing \(v\) could lose at most one earlier root, since every proper
loss follows both endpoints. Thus all candidate pairs lie on the path to
\(C=c(v)\). The deepest one covering all of \(Y\) has the smallest lost
set, by nesting. Its depth is \(\min_{z\in Y\smallsetminus\{v\}}r_C(z)\). A
zero means that no internal cut exists. In this case return \(\{d\}\),
since every cut under consideration must kill \(d\).

Each cutoff now takes constant time on the \emph{completed} forest. Let
\(U=\operatorname{LCA}(C,c(z))\). If \(U=C\), return its depth.
Otherwise let \(A\) be the child of \(U\) toward \(C\). Below \(U\) only
endpoint membership can cover \(z\). If \(z\notin A\), return the depth
of \(U\). If \(z\in C\), return the depth of \(C\). In the remaining
case Lemma 5.2 returns the edge \(X'\to Y'\) on which \(z\) drops.
Return the depth of \(X'\). One level-ancestor lookup at the minimum
cutoff gives \(P\).

\textbf{Lifting the pair to the original graph.} Write \(P=\{u,v\}\).
For each \(x\in X\) lying in an endpoint block, put
\(\operatorname{tin}(x)\) on that side. For \(x\) in a third block
\(y\), add both exit intervals for \(y\) at \(P\) to their respective
sides. By Lemma 2.2, failures \(a\in D(u), b\in D(v)\) kill all of \(X\)
exactly when the ranks on each side lie inside its corresponding failed
subtree. Both sides receive at least one rank. Either both blocks meet
\(X\), or a properly lost block supplies nonempty exit intervals on both
sides. On each side take the dominator LCA of the vertices at its least
and greatest rank. Its subtree is the smallest that covers all required
ranks, since dominator subtrees are preorder intervals. Call the
resulting pair \(C_2(X)\). It kills \(X\) and preserves every vertex
preserved by a separating pair projecting to \(P\), since the selected
endpoints descend from the corresponding endpoints of that pair.

We show that this choice is furthest even among cuts with other
projections. Protect \(d\) and split each proper descendant into an
incoming and an outgoing copy joined by a unit arc. Direct original arcs
between the corresponding copies and draw an arc to a new sink from each
outgoing copy of \(X\). Give all these connectors capacity three. Work
inside \(D(d)\) with source \(d\). The minimum cut has capacity two
because \(P\) separates and no one internal vertex does. There is a
minimum cut with largest reachable source side {[}BCR18, §4.2{]}.
Indeed, the union of two reachable minimum-cut sides is reachable inside
the union. Submodularity of outgoing cut capacity and the lower bound of
two for their intersection show the union also has capacity two. Taking
all such unions yields a cut consisting of two split arcs. Its original
vertices form a pair \(F_*\) whose reachable side contains that of every
internal cut of size two. Outside \(D(d)\) every vertex has a source
path avoiding \(d\), so the same inclusion holds globally.

In particular, every vertex surviving \(P\) survives \(F_*\). Hence the
endpoints of \(F_*\) are dead under \(P\). Their projected roots are
also lost in the quotient under \(P\), since a surviving root outside
the two failed blocks retains its entire block. Let \(P_*\) be those two
projected roots. It cuts \(Y\). Every quotient path surviving \(P\)
avoids \(P_*\), and the choice of \(P\) gives the reverse inclusion of
reachable sides. These inclusion-minimal cuts with the same reachable
side are equal. Indeed, each cut vertex has an incoming arc from the
reachable side by minimality, and every arc leaving that side ends in
the cut. Thus \(F_*\) projects to \(P\). Our construction within those
two blocks preserves its entire surviving side. Finally, if \(F\) kills
\(d\), its surviving paths avoid \(D(d)\) and hence survive the selected
internal pair. This proves the required inclusion for every admissible
\(F\).

Every path to \(X\) meets \(C_2(X)\). Conversely, if \(F\) kills \(X\),
the inclusion just proved implies that \(F\) kills every pivot. This
proves the Boolean equivalence. Given summaries for two sets, take the
summary of the at most four pivots in their union. The equivalence gives
exactly the same failure sets killing this union as kill the original
union, so the largest-side property also carries over. A merge uses a
bounded number of static lookups, including one inverse-preorder lookup
for each extreme rank. Repeatedly merging a singleton into the current
summary gives the one-pass bound. \ensuremath{\square}

\hypertarget{statement-6-2}{}

\textbf{Corollary 6.2 (a four-incoming-arc preserver).} In \(O((n+m)L)\)
deterministic time and \(O(n+m)\) working words one can select at most
\(4(n-1)\) original arcs preserving \(R(F)\) for every \(|F|\le2\). Each
vertex has at most four incoming arcs in the subgraph. Some DAGs require
four at a single vertex.

\emph{Proof.} On the reduced DAG, stream the initially reachable
incoming tails of each head. Keep a subset \(B\) representing their
reachability disjunction. After adding a distinct tail, test each
\(x\in B\) by deleting the pivots of \(B\smallsetminus\{x\}\). If \(x\)
survives, these failures isolate it from all other members. If some set
of at most two failures isolates \(x\), the largest-side property in
Lemma 6.1 guarantees that \(x\) survives this test. Remove \(x\) when it
fails the test. This preserves the disjunction, and an isolation witness
remains valid when other elements are removed.

The improved anti-isolation lemma {[}HSW25, Lemma 2.3{]} bounds an
irredundant list by \(2^2=4\). To apply its edge-failure statement,
split each nonroot vertex, translate an isolating vertex failure into
deletion of its split arc, and observe each listed tail at its outgoing
copy. An isolating witness leaves the source alive. A row with the
source as a tail may keep the direct source arc alone, since every
surviving path starts at the source. Thus an insertion tests at most
five candidates, using constant time per test. Retain one actual input
arc for each selected tail, choosing any one parallel copy. For an
unfailed head other than the source, reachability is the disjunction
over its incoming tails. A failed head is unreachable in both graphs.
Topological induction shows that the retained arcs give the original
reachability at every vertex under each failure set. The input is
scanned once after building the index.

To force four arcs, let \(r\) have two children with two leaves each,
and draw an arc from each of the four leaves to a common head. Fail a
leaf's sibling and the opposite branch root. Its arc is then the only
surviving way into the head. Each of the four arcs is forced by one such
choice. Baswana, Choudhary and Roditty give the indegree bound \(2^k\)
for general digraphs in \(O(2^k mn)\) construction time {[}BCR18,
Theorem 2{]}. The construction here obtains the bound for \(k=2\) within
the preprocessing time of Theorem 1.1 on its graph classes. \ensuremath{\square}

\subsubsection{Proof of Corollary 1.3}\label{proof-of-corollary-1.3}

Handle \(r=t\), initial unreachability and failure of either endpoint
directly. Two searches find the vertices lying on an \(r\)-to-\(t\)
path. Topologically rank these vertices and ignore failures outside
them. Write \(a<b\) for increasing rank, and let \(h_t(x)\) be the
largest rank of a head of an outgoing arc from \(x\) in this subgraph,
defaulting to the rank of \(x\). All these maxima take one arc scan. For
three distinct remaining internal failures \(a<b<c\), \[
 t\in R(\{a,b,c\})
 \quad\Longleftrightarrow\quad
 \exists x\in R(\{a,b\})\text{ on an }r\text{-to-}t\text{ path with }
        \operatorname{rank}(x)<\operatorname{rank}(c)<h_t(x).
\] A surviving path has consecutive vertices strictly on opposite sides
of \(c\). Conversely, take a surviving prefix to such an \(x\), the arc
to a head attaining \(h_t(x)\), and a path from that head to \(t\). The
prefix precedes \(c\), and the suffix follows all three failures. The
strict inequalities exclude arcs landing on or leaving the failed
vertex.

Build the two-failure index on the DAG. In a balanced segment tree on
the ranks, cover the open rank interval
\((\operatorname{rank}(x),h_t(x))\) by its maximal contained tree
intervals. There are \(O(L)\) per \(x\), with at most two per level.
Merge the singleton \(x\) into the summary at each such node. Once all
intervals are installed, propagate each parent's summary into its two
children, proceeding from root to leaves. By Lemma 6.1, the summary at
rank \(j\) represents exactly the disjunction over tails whose intervals
contain \(j\), for every pair of failures. The chosen pivots may lie
upstream of these tails.

The \(O(nL)\) insertions and \(O(n)\) propagations each cost constant
time. Retain at most two pivot IDs per rank, the rank map and the
two-failure index. With three relevant failures, probe the pivots at the
rank of \(c\) under \(\{a,b\}\) and take the disjunction. With fewer,
query \(t\) itself in the pair index. The temporary segment tree uses
\(O(n)\) words. Two fixed targets need two sets of rank summaries and
may share the original two-failure index. \ensuremath{\square}

For fixed source and sink in arbitrary digraphs, Ahi et al.~give an
\(O(n\log n)\)-space oracle with \(O(\log n)\) query time for any
constant number of edge failures {[}ACPPS26, Corollary 1.6{]}. Splitting
internal vertices transfers that guarantee to vertex failures. Corollary
1.3 gives linear space and constant query time for three vertex failures
on DAGs and reducible flowgraphs. Its interval endpoints \(h_t(x)\)
depend on the target chosen in advance.

\subsection{7. Guarded decoders and higher
sensitivity}\label{guarded-decoders-and-higher-sensitivity}

A guarded Boolean decoder supplies one application in which a list of
targets is more natural than a single target. Its DAG has a root, sinks
of constant value zero, labelled terminal sinks, OR gates, and guards.
Any number of terminals may carry the same label \(i\), denoted \(h_i\).
A guard has one child and a set of labels. For an input set \(K\), a
terminal \(h_i\) is true if \(i\in K\), and a guard passes its child's
value if its label set is disjoint from \(K\). Edges point from a gate
to its children. Let \(G_{\mathrm{dec}}\) count the declared labels,
vertices, arcs, guard memberships and output root.

The reference value is the output at \(\{t_0\}\), for a specified label
\(t_0\). In the \emph{healthy-zero} case this value is zero. A detecting
set changes the output from its reference value, so here it makes the
output one. Admissible test sets are nonempty and must contain a
prescribed \(Q\), either \(\varnothing\) or \(\{t_0\}\). Delete once all
guards meeting \(Q\), with their incident arcs. The \emph{residual
multiplicity} \(\mu\) is the maximum, over labels \(i\ne t_0\), of the
number of remaining guards containing \(i\), with maximum zero for an
empty candidate set.

\hypertarget{statement-7-1}{}

\textbf{Corollary 7.1 (a guarded output of residual multiplicity two).}
For one supplied healthy-zero guarded output with \(\mu\le2\), the
existence of an admissible detecting set is decidable in
\(O(G_{\mathrm{dec}}\log(G_{\mathrm{dec}}+2))\) time and
\(O(G_{\mathrm{dec}})\) working words. A positive answer identifies an
admissible detecting set.

\emph{Proof.} A true output has a path to a true terminal on which every
guard passes. To obtain the path choose a true child at each OR and
follow the unique child of each true guard. Conversely any such path
suffices. If \(K\) makes the output true by reaching \(h_i\), the same
path is true on the subset \(Q\cup\{i\}\). The label \(i\) differs from
\(t_0\), since a witnessing path ending at \(h_{t_0}\) would already be
true on the reference singleton.

If the common deletion removes the root, detection is impossible.
Otherwise use the surviving root as source in the residual DAG. For each
\(i\ne t_0\), take the remaining guards containing \(i\) as the failed
vertices, and take all terminals of label \(i\) as its target list. A
positive list gives the test \(Q\cup\{i\}\). Each remaining guard
membership and terminal is scanned once in building the lists, and the
number of queries is at most the number of declared labels. Both \(n+m\)
and \(q+M\) of the resulting batch are \(O(G_{\mathrm{dec}})\).
Corollary 1.2 therefore gives the claimed time and space. \ensuremath{\square}

For the drive-one first-stage bridge in a priority controller, the
reachable-set theorem of {[}Sha26, Theorem 4.1{]} identifies
\(Q=\{t_0\}\) for one request bus and \(Q=\varnothing\) for at least
two. It also realizes an admissible detecting set by primary inputs.
Corollary 7.1 concerns the decoder-level computation for a supplied
healthy-zero output. Recovering circuit roles from an unannotated
formula is a separate problem.

\subsubsection{A region with two
entries}\label{a-region-with-two-entries}

Let \(H\) be a set of vertices excluding \(r\), and suppose every arc
into \(H\) from outside ends at one of two specified entries
\(E\subseteq H\) (one entry is also allowed). Fix these entries before
preprocessing. For any \(|F|\le3\), Corollary 1.3 gives both entry
statuses in constant time. If \(|F\cap H|\le2\), then for \(t\in H\) \[
 t\in R(F)\quad\Longleftrightarrow\quad
 \text{some } e\in E\cap R(F) \text{ reaches }t\text{ in }G[H]-(F\cap H).
\] Indeed, use the last entry on a surviving path. In the opposite
direction concatenate a surviving prefix to \(e\) and an internal suffix
to \(t\). Build a two-failure index on the induced DAG from each entry.
At most two probes per listed target suffice after the entry statuses
are known. For a common region the total time over \(q\) lists and \(M\)
target occurrences is \(O((n+m)L+q+M)\), including all preprocessing,
reading the triples and combining the answers.

One case guaranteeing the internal-fault condition is a set \(F\) of up
to three nonroot vertices reached by paths disjoint outside \(r\), one
path to each failed vertex. Paths to faults inside \(H\) use distinct
first entries. Each such entry either is the fault itself or survives,
since the other failed vertices lie on their own disjoint paths.
Consequently \(F_H=(F\cap H)\cup(E\smallsetminus R(F))\) also satisfies
\(|F_H|\le |E|\) and \(R(F_H)\cap H=R(F)\cap H\). A path surviving \(F\)
avoids \(F_H\). Conversely a path into \(H\) surviving \(F_H\) has a
last entry that survives \(F\), followed by an internal suffix avoiding
\(F\).

Handle the source and initially unreachable targets directly. If the
entries are unspecified, seek a common separator for the union of the
remaining targets. Split non-source vertices with unit-capacity arcs,
give original connectors capacity three, and join the target out-copies
to a private sink by capacity-three arcs. At most three unit
augmentations either certify that there is no separator of size at most
two or identify one from the final residual reachable side. For an empty
target union the answers are immediate. Otherwise let \(E\) be the
separator and take \(H\) to be the initially reachable vertices lost on
deleting \(E\). Its entering arcs all end at \(E\). The network
construction, searches, region recovery and list handling add
\(O(n+m+q+M)\) work. For unlinked faults the condition \(|F\cap H|\le2\)
is tested on this recovered region. On reducible inputs use the DAG from
Section 2 throughout.

\subsubsection{Higher sensitivity}\label{higher-sensitivity}

\hypertarget{statement-7-2}{}

\textbf{Question 7.2 (higher sensitivity).} For arbitrary \(\mu\ge3\),
can a deterministic combinatorial algorithm decide whether any listed
target survives in any query on a DAG in \(\widetilde O(2^\mu S_\mu)\)
total time, where \(S_\mu=n+m+q+\sum_i(|F_i|+|T_i|)\) and
\(|F_i|\le\mu\)?

For zero failures a single search suffices. For one failure a dominator
tree and its subtree intervals give a linear total bound with a
linear-time dominator construction {[}BGK08{]}. Corollary 1.2 handles
two failures at arbitrary depth and returns every list answer. At three
failures, different targets can induce different families of intervals
in Corollary 1.3. The cost of constructing or sharing their summaries
for arbitrary target lists remains open. A \(k\)-failure reachability
preserver on a general digraph has \(O(2^k n)\) arcs {[}BCR18{]}, but
traversing it separately may incur this cost for each distinct failure
set.

There is also a limit to using the same pair forest on irreducible
inputs. In the graph with arcs
\(r\to a,r\to b,a\to x,b\to y,x\to y,y\to x\), the dominator tree is
flat. Deleting \(a,b\) loses both \(x\) and \(y\), although neither has
exactly \(a,b\) as its predecessors. Thus the first-proper-loss step of
Lemma 3.1 requires the acyclic quotient.

\subsection{Computational checks and
formalization}\label{computational-checks-and-formalization}

On all 191,294 topologically ordered simple DAGs through seven vertices
with a flat dominator tree and source first, explicit enumeration
produced 42,232 instances of the exit-set identity in Theorem 4.1. All
agreed as sets of exits. Both terms were indispensable in 20,052
coordinates. The logarithmic-query DAG construction agreed with direct
deletion search on 421,402 choices of graph, source, target and failure
set on all 1,099 ordered simple DAGs through five vertices.

For the constant-time lookup, 593,616 query answers agreed with direct
search on exhaustive and sampled DAGs. The fixed-target construction
agreed on 172,151 reachability tests with up to three failures. For the
two-pivot summary, 786,592 disjunction tests and 316,047 comparisons of
reachable-side inclusion agreed. An end-to-end test enumerated all
16,585 choices of a labelled loopless digraph through four vertices and
a source, keeping the reducible inputs and adding two larger cyclic
multigraph examples. On these inputs the two-failure oracle agreed with
search on the original graph in 530,773 queries, the fixed-target oracle
in 723,166 queries with up to three failures, and the preserver in
132,993 comparisons of whole reachable sets.

These Python checks exercise correctness. The programs use explicit
dominator sets and tree lookup tables that can occupy superlinear space.
The space and worst-case time bounds in Theorem 1.1 and Corollary 1.3
follow from the constructions and linear-space static tree primitives.

The published Lean 4 package {[}ShaL26{]} proves the DAG implementation
in Proposition 5.3, including correctness, construction time, peak and
retained words, and query time. Its selected declaration is
\texttt{PaperB.BytecodeContract.twoFailureOracleBytecode}, with the
standard axioms of propositional extensionality, classical choice and
quotient soundness. The Lean 4 formalization of the main oracle theorem
is described in the software declaration below.

\subsection{Declarations}\label{declarations}

\textbf{Software availability.} Theorem 1.1 is formalized in Lean 4 as
\texttt{PaperB.Palomar.twoFailureOracleV14}. The registered declaration
covers the correctness and word-RAM bounds of the single-source
two-failure oracle on DAGs and reducible flowgraphs. The Apache-2.0
source is available at the
\href{https://github.com/shaikidris/paper-b-palomar/tree/5712854c5c02f0b754587841d3674fbd1e545d53}{registered
Git revision}. The formalization is recorded in
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000076&version=1}{Palomar,
version 1}.

\textbf{Funding.} No external funding was received for this research.

\textbf{Competing interests.} The author declares no competing
interests.

\textbf{AI assistance.} OpenAI Codex and ChatGPT assisted with
mathematical exploration and manuscript preparation. The author reviewed
the AI-assisted material and takes full responsibility for the
manuscript.

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  {[}ACPPS26{]} M. Ahi, K. Choudhary, S. Pande, Pushpraj and L. Saggi.
  Maximum-flow and minimum-cut sensitivity oracles for directed graphs.
  \emph{ITCS 2026}, article 5.
  \href{https://doi.org/10.4230/LIPIcs.ITCS.2026.5}{Article}
\item
  {[}BCR18{]} S. Baswana, K. Choudhary and L. Roditty. Fault-tolerant
  subgraph for single-source reachability: general and optimal.
  \emph{SIAM Journal on Computing} 47, 2018.
  \href{https://doi.org/10.1137/16M1087643}{Article}
\item
  {[}BFC00{]} M. A. Bender and M. Farach-Colton. The LCA problem
  revisited. \emph{LATIN 2000}, 88--94.
  \href{https://doi.org/10.1007/10719839_9}{Article}
\item
  {[}BFC04{]} M. A. Bender and M. Farach-Colton. The level ancestor
  problem simplified. \emph{Theoretical Computer Science} 321, 5--12,
  2004. \href{https://doi.org/10.1016/j.tcs.2003.05.002}{Article}
\item
  {[}BGK08{]} A. L. Buchsbaum, L. Georgiadis, H. Kaplan, A. Rogers, R.
  E. Tarjan and J. R. Westbrook. Linear-time algorithms for dominators
  and other path-evaluation problems. \emph{SIAM Journal on Computing}
  38, 1533--1573, 2008.
  \href{https://doi.org/10.1137/070693217}{Article}
\item
  {[}Cho16{]} K. Choudhary. An optimal dual fault tolerant reachability
  oracle. \emph{ICALP 2016}, article 130.
  \href{https://doi.org/10.4230/LIPIcs.ICALP.2016.130}{Article}
\item
  {[}Cho17{]} K. Choudhary. \emph{Compact and Efficient Fault Tolerant
  Structures for Directed Graphs}. PhD thesis, IIT Kanpur, 2017.
  \href{https://www.cse.iitk.ac.in/users/keerti/papers/thesis.pdf\#page=56}{Theorem
  3.2}
\item
  {[}DLW14{]} E. D. Demaine, G. M. Landau and O. Weimann. On Cartesian
  trees and range minimum queries. \emph{Algorithmica} 68, 610--625,
  2014. \href{https://doi.org/10.1007/s00453-012-9683-x}{Article}
\item
  {[}GT15{]} L. Georgiadis and R. E. Tarjan. Dominator tree
  certification and divergent spanning trees. \emph{ACM Transactions on
  Algorithms} 12, article 11, 2015.
  \href{https://doi.org/10.1145/2764913}{Article} ·
  \href{https://arxiv.org/pdf/1210.8303\#page=12}{Author version, §3}
\item
  {[}HSW25{]} G. Hoppenworth, T. Saranurak and B. Wang. Near-optimal
  fault-tolerant strong connectivity preservers. \emph{FOCS 2025}.
  \href{https://doi.org/10.1109/FOCS63196.2025.00085}{Article} ·
  \href{https://arxiv.org/html/2510.02562v1}{Lemma 2.3, author version}
\item
  {[}HU74{]} M. S. Hecht and J. D. Ullman. Characterizations of
  reducible flow graphs. \emph{Journal of the ACM} 21, 367--375, 1974.
  \href{https://doi.org/10.1145/321832.321835}{Article}
\item
  {[}Kar88{]} K. Karplus. \emph{Representing Boolean Functions with
  If-Then-Else DAGs}. Technical report UCSC-CRL-88-28, University of
  California, Santa Cruz.
  \href{https://tr.soe.ucsc.edu/sites/default/files/technical-reports/UCSC-CRL-88-28.pdf}{Report,
  §§2.3--2.4}
\item
  {[}LT79{]} T. Lengauer and R. E. Tarjan. A fast algorithm for finding
  dominators in a flowgraph. \emph{ACM Transactions on Programming
  Languages and Systems} 1, 121--141, 1979.
  \href{https://doi.org/10.1145/357062.357071}{Article}
\item
  {[}Mye83{]} E. W. Myers. An applicative random-access stack.
  \emph{Information Processing Letters} 17, 241--248, 1983.
  \href{https://publications.mpi-cbg.de/Myers_1983_6328.pdf}{Article,
  §§3--4}
\item
  {[}Sha26{]} I. A. Shaik. \emph{Polynomial Fault Detection Without
  Bounded Width: Exact Reachable Sets in Priority Controllers}. Version
  1.1, 2026. \href{https://doi.org/10.5281/zenodo.23589156}{Preprint}
\item
  {[}ShaL26{]} I. A. Shaik. \emph{Reachability After Two Vertex Failures
  in DAGs}. Lean 4 formalization of version 1.3, Theorem 1.1, 2026.
  \href{https://github.com/shaikidris/paper-b-palomar/tree/7ece5d6f71c5e77d6d0334c6966a7f3f8838d411}{Pinned
  theorem and verification record} ·
  \href{https://doi.org/10.5281/zenodo.24350515}{Version 1.3 of the
  paper}
\item
  {[}TD15{]} M. Teslenko and E. Dubrova. \emph{A Linear-Time Algorithm
  for Finding All Double-Vertex Dominators of a Given Vertex}. 2015.
  \href{https://arxiv.org/abs/1503.04994}{Author paper}
\item
  {[}TDT06{]} M. Teslenko, E. Dubrova and H. Tenhunen. An efficient
  algorithm for computing common double-vertex dominators. \emph{IADIS
  International Conference Applied Computing}, 34--41, 2006.
  \href{https://www.iadisportal.org/digital-library/an-efficient-algorithm-for-computing-common-double-vertex-dominators}{Publisher
  record}
\item
  {[}Tes08{]} M. Teslenko. \emph{All Around Logic Synthesis}. Doctoral
  thesis, KTH, 2008.
  \href{https://www.diva-portal.org/smash/get/diva2:13508/FULLTEXT01.pdf\#page=60}{Chapter
  3}
\end{itemize}

\end{document}